\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}

\title{Randomized Online Scheduling of Equal-Length Intervals:\\A Competitive Ratio Below $1.91038$}
\author{Sebastian Senge, Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Intervals of equal length and arbitrary weights are released online on one machine. The machine must start each interval at its release or lose it, and may abort a running interval, which then earns nothing. We show that a randomized algorithm (against an oblivious adversary) has competitive ratio at most $237487841662501/124314647054940<1.91038$. The algorithm is a mixture of the algorithm of Fung, Poon and Zheng with an algorithm on pairs of slots in which every third slot is ignored; the joint law of a start threshold and a give-up level is chosen by a small linear program, and the bound is certified in exact rational arithmetic.
\end{abstract}

\section{Model and results}

Jobs have length $1$, a release time $r\ge0$ and a weight $w\ge0$. A job is started at its release or never; the running job may be aborted for a new job, and then earns $0$; only completed jobs earn their weight. The input is fixed in advance. The ratio is at most $c$ if for every input the expected online weight is at least $1/c$ times the largest weight of a set of pairwise compatible jobs (jobs released at least $1$ apart are compatible). There is no additive term. Unit slots are $[s,s+1)$ for integers $s$ after a fixed origin; a job belongs to the slot of its release time.

\paragraph{Previous best bounds.} Ratio $2$ \cite{FPZ14}; at most $29258/15279\approx1.91491$ \cite{G26}. The lower bound $1+\ln2+10^{-6}\approx1.693$ in \cite{G26} raises the bound $1+\ln2$ of \cite{EL10}; the lower bound is not improved here. The bound here is smaller than $29258/15279$ by about $0.0045$. To our knowledge it is new.

\paragraph{Scope.} The algorithm is a modification of the one in \cite{G26}: the same structure, with a different mixing probability; the joint law of the start threshold and of the give-up level is chosen by a small linear program. Weights are real numbers at least $0$. The best ratio is not determined.

\begin{theorem}\label{thm:main}
There is a randomized online algorithm with competitive ratio at most $237487841662501/124314647054940<1.91038$.
\end{theorem}

\section{Algorithm $P$ on a pair of slots}

\emph{Data.} Cells $t_0<\dots<t_K=1$ of $[t_0,1]$ (here $t_0=2/5$), thresholds $1\le q_1<\dots<q_L$, and integer masses $n[i][l]$: for $i<K$, $\tau$ is uniform in the cell $(t_i,t_{i+1}]$ and $\theta=q_l$; the row $K$ stands for $\tau=1$. Dividing by the total gives a probability law $\nu$ of $(\tau,\theta)$. Let $\rho$ be the density of $\tau$ on $(t_0,1)$, with $\rho=0$ on $(0,t_0]$.

\textbf{(C0)} $\rho$ is nondecreasing from cell to cell.

\begin{lemma}\label{lem:1}
For weights $0\le m<w\le M$ put $p(m,w,M)=\nu(\tau\in(m/M,w/M])$. Then $p$ is nonincreasing in $M\ge w$.
\end{lemma}
\begin{proof}
For $M>w$ the atom at $1$ is not in the interval, and the length $(w-m)/M$ of the interval shrinks while the interval moves left, where the nondecreasing density is not larger. Formally, for $M>w$, $p=\int_m^w\rho(s/M)\,ds/M$, and both $\rho(s/M)$ and $1/M$ are nonincreasing in $M$. From $M=w$ to $M>w$ the atom is lost, which only lowers $p$.
\end{proof}

Let $I_1=[s,s+1)$ and $I_2=[s+1,s+2)$ be a pair of slots; the machine is idle at $s$ and the slot $[s+2,s+3)$ is ignored.

\emph{Slot 1.} Let $M$ be the largest weight so far in the slot. For a job $j$ let $m_j$ be the largest weight released before it in the slot ($0$ if there is none). The algorithm keeps the invariant $\Pr(j\text{ runs})=p(m_j,w_j,M)$ for every record $j$ ($w_j>m_j$); these numbers sum to $1$. When a new record of weight $M'$ arrives, the running job $j$ is kept with probability $p(m_j,w_j,M')/p(m_j,w_j,M)$ (at most $1$ by Lemma~\ref{lem:1}; $0$ if the denominator is $0$), otherwise the new job is started; the new job then has the remaining probability, which is $p(M,M',M')$. Non-records are ignored. At the end of slot 1, with $B$ the largest weight of the slot, the running job $f$ has the law of ``first job of weight $\ge\tau B$''. Draw $(\tau,\theta)$ from $\nu$ conditioned on $\tau B\in(m_f,w_f]$. Then $(\tau,\theta)$ has law $\nu$ and $f$ is the first job of slot 1 with weight $\ge\tau B$.

\emph{Slot 2.} If $f$ is still running when a job $z$ arrives with $w_z\ge\theta B$ and $z$ is a record of slot 2, abort $f$ and start $z$. Once $f$ was aborted or has ended, start every job that is heavier than all jobs released since then (for an aborted $f$, $z$ included). If slot 1 has no positive weight, start every record of slot 2. All jobs end before $s+3$.

\section{Income of a pair}

Let $y$ be the weight of a job of slot 1 and $x$ the weight of a job of slot 2 released at least one unit later ($y=0$ or $x=0$ if absent), and $B,C$ the largest weights of the slots. Let $A\ge0$, $0\le A'\le1$ and $\mu\ge0$ be constants. For an index $g$ with $1\le g\le L$ write $\kappa_i$ for $\nu(\text{cell }i,\ \theta\ge q_g)$ (the row $K$ is the atom $\tau=1$), $\mathrm{mid}_i$ for the midpoint of cell $i$ ($\mathrm{mid}_K=1$), and $U(y)=\sum\{\kappa_i:\ i<K,\ t_{i+1}\le y\}$, and at $y=1$ once this value and once with $\kappa_K$ added. Sums over $i$ run over $0\le i\le K$.

\begin{lemma}\label{lem:2}
If (C0) and the following conditions hold, then $\E[\text{income}]\ge A\,y+A'x-\mu B$.
\begin{itemize}
\item \textbf{(C1)} For every $g$, every $c\in\{q_{g-1},q_g\}$ ($q_0:=0$), every $x\in\{0,c\}$ and every $y\in\{t_0,t_1,\dots,t_K=1\}$ (at $y=1$ both without and with the atom):
\[
\sum_i\kappa_i\,\mathrm{mid}_i+\Bigl(1-\sum_i\kappa_i\Bigr)c+x\,U(y)\ \ge\ A\,y+A'x-\mu,
\]
where $U(t_0)=0$.
\item \textbf{(C3)} $q_L\ge A+A'q_L-\mu$.
\end{itemize}
\end{lemma}
\begin{proof}
If $B=0$ the income is $C\ge x\ge A'x$. Otherwise scale $B=1$ and fix $(\tau,\theta)$.

(i) $\theta\le C$. If $f$ is aborted at $z$, then $z$ is a record of slot 2 and all later heavier jobs are taken, so the income is $C$. If $f$ ended first, the first job of weight $\ge\theta$ was released at or after the end of $f$ (it is a record of slot 2), hence so was a job of weight $C$, and the income is at least $C$.

(ii) $\theta>C$. Then $f$ is never aborted and earns $w_f\ge\tau$. If moreover $\tau\le y$, the job of weight $y$ has weight $\ge\tau$, so $f$ is released no later than it, $f$ ends no later than $x$ is released, and after $f$ the algorithm also earns at least $x$. So the income is at least $\tau+x\,\mathbf 1[\tau\le y]$.

Thus $\E[\text{income}]\ge\Psi(y,x,C):=C\,\nu(\theta\le C)+\int_{\theta>C}(\tau+x\,\mathbf 1[\tau\le y])\,d\nu$. We claim $\Psi\ge A\,y+A'x-\mu$ for all $0\le y\le1$ and $0\le x\le C$. For $C\in[q_{g-1},q_g)$ ($q_0:=0$) the event $\theta>C$ is $\theta\ge q_g$ and does not change, so for fixed $y$ the difference is affine in $(x,C)$; its minimum over the closed region $0\le x\le C$, $q_{g-1}\le C\le q_g$ is at $x\in\{0,C\}$, $C\in\{q_{g-1},q_g\}$. For fixed $(x,C)$ it is affine in $y$ on every cell and is at least as large for $y<t_0$ as at $t_0$; at $y=1$ the two values without and with the atom are checked. These finitely many inequalities are (C1). For $C\ge q_L$, $\Psi=C$ and $C-A\,y-A'x+\mu\ge(1-A')C-A+\mu$, which is nondecreasing in $C$, so $C=q_L$ suffices: this is (C3).
\end{proof}

\section{The mixture}

\begin{lemma}\label{lem:3}
Under the conditions of Lemma~\ref{lem:2} the best randomized ratio is at most $(3+2\mu)/(A+A')$.
\end{lemma}
\begin{proof}
Unit slots; $B_i$ is the largest weight released in slot $i$ and $y_i$ the weight of the job of a fixed feasible schedule released in slot $i$ (at most one, $0$ if none).

\emph{Algorithm 1} (\cite{FPZ14}): a fair coin picks the odd or the even slots; run the records of the chosen slots. The income is $\frac12\sum B_i$.

\emph{Algorithm 2}: choose one of the three residues mod $3$ uniformly, ignore these slots (an empty slot is put before slot $0$), and run $P$ on the pairs between them. The scheduled jobs of slots $i,i+1$ are compatible, so Lemma~\ref{lem:2} applies; each slot is first with probability $1/3$ and second with probability $1/3$. The income is at least $\frac13\sum_i\bigl((A+A')y_i-\mu B_i\bigr)$.

Use Algorithm 2 with probability $q=3/(3+2\mu)$ and Algorithm 1 otherwise. The coefficient of $B_i$ is $(1-q)/2-q\mu/3=0$ and that of $y_i$ is $(A+A')/(3+2\mu)$.
\end{proof}

\section{The certificate}

The certificate has $36$ cells on $[2/5,1]$, $32$ thresholds $q_l$ (the last is $6$), integer masses, and $A=3.305409$, $A'=0.838425$, $\mu=2.4581425688\ldots$ (exact rationals in the file). The exact check of (C0), (C1) and (C3) in rational arithmetic has $0$ violations and gives the ratio $(3+2\mu)/(A+A')=237487841662501/124314647054940<1.91038<29258/15279$. By Lemmas~\ref{lem:1} to~\ref{lem:3} this proves Theorem~\ref{thm:main} for all inputs. The certificate (\texttt{ub\_36.json}) and the checking script (\texttt{verify\_ub.py}, under one second) are in the repository \url{https://github.com/ssenge/LAIF} under \texttt{laif/online-equal-length-intervals-randomized}.

The author chose the problems and is responsible for the content.

\end{document}